\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,xcolor}
\usepackage[width=151mm,height=231mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{163C54}
\definecolor{sea}{HTML}{006864}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
pdftitle={A logarithmic transfer scale and two plaquette correlations in an SU(3) lattice model},
pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers LI}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]

\newtheorem{lem}[thm]{Lemma}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\ii}{\mathrm i}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Cov}{Cov}

\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\supp}{supp}
\newcommand{\E}{\mathbb E}
\newcommand{\su}{\mathfrak{su}(3)}
\newcommand{\SU}{\mathrm{SU}(3)}

\newcommand{\HS}{\mathrm{HS}}
\newcommand{\g}{\mathfrak g}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\br}[2]{\langle #1,#2\rangle}
\begin{document}
\title[Strong coupling with three adjoint fields]{A logarithmic transfer scale and two plaquette correlations in an $\mathrm{SU}(3)$ lattice model}
\author{Rui Hao}
\date{}
\dedicatory{\upshape This is the fifty-first paper in the series \emph{Complex Geometry of Integers}.}
\begin{abstract}
We study a four-dimensional $\mathrm{SU}(3)$ lattice gauge model with three adjoint scalars and a sum of squares of deformed commutators. At strong coupling $g$ the time transfer operator on the orthogonal complement of the vacuum has norm comparable to $1/\log g$, uniformly in the lattice spacing $0<a\le1$. Two observables of the same adjacent plaquettes have one-step connected correlations of orders $(\log g)^{-8}$ and $(\log g)^{-12}$. Both have spectral support at energies $\log\log g+O(1)$ in lattice units. We derive these estimates from logarithmic shell volumes, an expansion with a small factor for each active site, and a positive integral operator for the common orientation of two holonomies.
\end{abstract}
\maketitle

\section{The model and the estimates}
Two plaquettes sharing an edge can have the same individual conjugacy
classes and the same commutator norm in two different configurations.
A second observable distinguishes them. Let $U,V\in\SU$ be the
holonomies of the two squares based at a common vertex. Write $D$ for
the adjoint representation.
Define $\chi(U)=\tr D(U)=|\tr U|^2-1$ and
\begin{align}
 B&=\tr\big((UV-VU)^*(UV-VU)\big)-16/3,\label{obsB}\\
 \Xi&=\chi(UV^{-1})-\tfrac18\chi(U)\chi(V).\label{obsX}
\end{align}
In the defining representation take the standard basis $e_1,e_2,e_3$ and set
\[
 U=2e_3e_3^*-I,\qquad
 v_\theta=\sin\theta\,e_1+\cos\theta\,e_3,\qquad
 V_\theta=2v_\theta v_\theta^*-I .
\]
Here $0\le\theta\le\pi/2$ is the angle between the $+1$ eigenlines. Both matrices
have eigenvalues $1,-1,-1$, so $\chi(U)=\chi(V_\theta)=0$.
On the span of $e_1,e_3$ the product $UV_\theta^{-1}$ is a rotation
through angle $2\theta$ up to orientation, and it fixes $e_2$. Thus
\[
 B=8\sin^2(2\theta)-16/3,\qquad
 \Xi=(1+2\cos(2\theta))^2-1 .
\]
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
Angle & $\tr(UV_\theta^{-1})$ & $B$ & $\Xi$\\
\midrule
$30^\circ$ & $2$ & $2/3$ & $3$\\
$60^\circ$ & $0$ & $2/3$ & $-1$\\
\bottomrule
\end{tabular}
\end{center}
The observable $B$ gives the same reading in both cases, while $\Xi$
changes sign. How much of this relative orientation persists from one
time slice to the next? We compare the one-step correlations of these
observables with their decay rates at large times.

\subsection*{Lattice action}
Put $\g=\su$ with real inner product $\br XY=-2\tr(XY)$, and let $D(U)=\Ad U$ in an orthonormal basis. On a finite box of $\Z^4$ take one $U_e\in\SU$ per positively oriented edge, with $U_{-e}=U_e^{-1}$, and a triple $\Phi_x\in\g^3$ at each vertex. Write $U_p$ for the ordered product around a plaquette. In open boxes we include only the cells of the box. We also use periodic boxes with side lengths tending to infinity. The density relative to product Haar and Lebesgue measures is proportional to $\exp(-S_a/g^2)$, where
\begin{align}
 S_a={}&2\sum_p(3-\Re\tr U_p)
  +\frac{a^2}{2}\sum_{e=(x,y)}\sum_{i=1}^3
         \|D(U_e)\Phi_{y,i}-\Phi_{x,i}\|^2 \notag\\
 &+\frac{a^4}{2}\sum_x\sum_{(i,j,k)\ {\rm cyclic}}
        \|[\Phi_{x,j},\Phi_{x,k}]-\Phi_{x,i}\|^2 .\label{action}
\end{align}
Haar measure has mass one. Gauge transformations act by $U_{xy}\mapsto k_x U_{xy} k_y^{-1}$ and $\Phi_{x,i}\mapsto D(k_x)\Phi_{x,i}$. In particular all three scalar fields are integrated over. Let the fourth axis be time.

At a vertex $x$ take the positively oriented spatial squares in the $12$ and $13$ planes, both starting with the edge from $x$ to $z=x+e_1$. Let $U,V$ be their holonomies based at $x$. 
Both observables use only links. The second has mean zero if $V$ alone is conjugated by an independent Haar element. In the opening family, $\theta=0$ gives $U=V$ and $\Xi=8$, whereas
$\theta=45^\circ$ gives $\Xi=0$. In particular $\Xi$ need not vanish
on commuting pairs.

Write $\ell=\log g$. All comparison constants below are uniform for $0<a\le1$ and $g$ sufficiently large. For $O=B,\Xi$ put $C_O(j)=\Cov(O_x,O_{x+je_4})$ in the infinite-volume law. The centering in this definition uses the interacting expectation.

\begin{thm}\label{main}
For some $g_0$ and every $g\ge g_0$, open boxes in the bulk and periodic boxes have the same translation-invariant local limit. Time reflection about sites and between sites is positive on gauge-invariant observables. Let $T$ be the resulting one-step transfer operator, and $T_\perp$ its restriction orthogonal to the constant state. Then
\begin{equation}\label{norm}
  \|T_\perp\|\asymp\ell^{-1}.
\end{equation}
With $k_B=4$ and $k_\Xi=6$, one has
\begin{equation}\label{decay}
 C_O(0)\asymp1,\qquad C_O(1)\asymp\ell^{-2k_O},\qquad
 \left(\frac{b}{\ell}\right)^{j-1}
 \le\frac{C_O(j)}{C_O(1)}
 \le\left(\frac{C}{\ell}\right)^{j-1}\quad(j\ge1)
\end{equation}
for constants $b,C>0$. In particular $C_\Xi(0)\to63/64$. For the probability spectral measure $\nu_O$ of the normalized centered state there is a common interval $J=[\delta/\ell,C/\ell]$, with fixed $\delta>0$, on which
\begin{equation}\label{window}
 \nu_B(J)\asymp\ell^{-7},\qquad \nu_\Xi(J)\asymp\ell^{-11}.
\end{equation}
\end{thm}

In the energy variable $-\log t$ both lower edges are $\log\ell+O(1)$. The estimates do not identify a common eigenvalue. In physical units the vacuum gap is divided by $a$, so a sequence staying in this strong-coupling range as $a\downarrow0$ has no bounded nonvacuum energy. The theorem concerns the action \eqref{action} with matter at fixed lattice parameters.

\subsection*{Earlier work}
Osterwalder and Seiler \cite{OS} established positivity and developed a rigorous strong-coupling theory on the lattice. M\"unster \cite{Mu} derived strong-coupling expansions for gauge-theory mass gaps. Suranyi \cite{Su} studied an effective action at strong gauge coupling for adjoint Higgs systems. The convergence thresholds for bosonic matrix integrals were determined by Austing and Wheater \cite{AW}. Their threshold for $\SU$ is four matrices. Here the three-matrix integral supplies logarithmically many shells before the kinetic cutoff. This leads to a logarithmic small parameter for the entire interacting system. We use the abstract polymer criterion of Koteck\'y and Preiss \cite{KP}. The model-specific estimates are a uniform cost per vertex including large fields and matching lower bounds for two link observables with different minimal supports.

\section{A logarithm from the single-site integral}
Use $X=a\Phi/\sqrt g$, $\lambda=a/\sqrt g$, $R=\|X\|$, $r=R/\sqrt g$ and $R_i(X)=X_i/\sqrt g$. Define
\[
 Q(X)=\sum_{\rm cyc}\|[X_j,X_k]\|^2,\qquad
 V_\lambda(X)=\tfrac12\sum_{\rm cyc}\|[X_j,X_k]-\lambda X_i\|^2 .
\]
For a vertex of degree $d$ write
\[
 Z_d=\int e^{-d r^2/2-V_\lambda(X)}\dd X,\qquad
 m_d(\dd X)=Z_d^{-1}e^{-d r^2/2-V_\lambda(X)}\dd X.
\]
We take boxes with every side of length at least three, so $4\le d\le8$. The one-site probability includes the full range of $r$.

\begin{lem}\label{shell}
Uniformly in $d$ and the parameters, $Z_d\asymp\ell$ and for each fixed $h>0$,
\[
 \int r^h\dd m_d\ll_h\ell^{-1},\qquad
 m_d(\mathcal A)\gg\ell^{-1},\qquad
 \mathcal A=\{1/3\le r\le1/2,\ \|X_1\|\ge0.99R\}.
\]
On $r>1$ the radial image of $Z_d^{-1}e^{-V_\lambda(X)}\dd X$ is bounded above by $C\ell^{-1}\dd r/r$.
\end{lem}
\begin{proof}
First, for $R\ge C\lambda$,
\begin{equation}\label{far}
 V_\lambda(X)\ge c(Q(X)+\lambda^2 R^2).
\end{equation}
By scaling it suffices to prove the $\lambda^2 R^2$ bound at $\lambda=1$. Otherwise $R\to\infty$ with each defect $o(R)$. After a cyclic permutation $\|X_3\|\ge R/\sqrt3$. Diagonalize $\ii X_3$ and separate its spectrum at an adjacent gap of size at least $cR$, possible by tracelessness. For the upper spectral projection $P$ we have $|\tr(PX_3)|\gg R$. Since $[X_3,X_j]=O(R)$, $j=1,2$, the off-block parts of both other matrices are bounded. Thus $\tr(P[X_1,X_2])=O(1)$ by cancellation of the internal commutator trace, a contradiction. The triangle inequality gives the $Q$ bound. This also proves finite-volume integrability for every fixed $a>0$.

We next show
\begin{equation}\label{vol}
 \operatorname{vol}\{L\le R\le 2L,\ Q\le1\}\ll1\qquad(L\ge1).
\end{equation}
In $\mathfrak{su}(2)^3$, with commutators bounded by any fixed constant, the volume up to radius $L$ is $O(L)$. Indeed, identify the bracket up to scale with the cross product. On a dyadic shell where the largest vector has size $s\ge1$, its volume is $O(s^3)$. Each remaining vector has longitudinal range $O(s)$ and two transverse ranges $O(s^{-1})$, giving $O(s)$ in total on the shell. Sum the shells and include the unit ball.

In $\g^3$ diagonalize a largest matrix. Separate one eigenvalue from the other two by gaps $\gg L$. The Weyl density is at most $CL^4\delta^2$ where $\delta$ is the internal gap of the pair. The two other matrices have eight real off-block coordinates in total, all $O(L^{-1})$ by the commutator bounds. The three scalar block coordinates have volume $O(L^3)$. The three traceless two-by-two blocks have commutators $O(1)$, since the off-block corrections are $O(L^{-2})$. Their remaining integral, including $\delta^2\dd\delta$, is $O(L)$ by the preceding estimate. Indeed that factor is the radial measure of the diagonalized traceless block and one can restore its angular integration by simultaneous rotation of the other two blocks after enlarging to invariant norm and commutator bounds. The product $L^4L^{-8}L^3L$ gives \eqref{vol}.

Homogeneity in dimension 24 gives a bound $Ct^6$ with $Q\le t$ in \eqref{vol}, using the ball bound if $L/t^{1/4}<1$. Hence the integral of $e^{-cQ}$ on each dyadic shell is bounded. Its angular average decreases with radius. Integrating on $[R/2,R]$ shows that its radial density at $R\ge2$ is $O(1/R)$. By \eqref{far} this upper bound applies to $e^{-V_\lambda}$ for all $R\ge1$, adjusting constants on bounded radii.

For a lower bound take a shell of scale $L\gg1$ with $\lambda L\le1$. Take the eigenvalues of $\ii X_1$ separated by distances comparable to $L$, with $\|X_1\|$ in a fixed relative subinterval of the shell. Its volume is $\gg L^8$. In this frame take the four diagonal coordinates of $X_2,X_3$ in intervals of length $cL$ around zero and the twelve real off-diagonal coordinates in intervals of length $c/L$. For small fixed $c$ these choices give $\|X_1\|\ge0.99R$, bounded commutators and volume $\gg L^8 L^4 L^{-12}=1$. This construction works on any fixed shell of positive relative width by reducing $c$. Hence the weighted volume is bounded below on each such shell up to $\sqrt g$, since $\lambda\sqrt g=a\le1$. In particular it is bounded below on the part of $[\sqrt g/3,\sqrt g/2]$ in $\mathcal A$.

Summing up to $\sqrt g$ and using the Gaussian cutoff above that radius gives $Z_d\asymp\ell$. Inserting $r^h$ makes the unnormalized integral bounded, by the radial estimate and $\int_0^\infty r^{h-1}e^{-d r^2/2}\dd r<\infty$. Division by $Z_d$ gives all assertions.
\end{proof}

\section{Connected expansion and transfer}
Relative to independent $m_{d_x}$ and independent Haar links, the remaining factors are $1+f_e$ and $1+f_p$ with
\begin{align*}
 A(U;X,Y)&=\sum_i\br{R_i(X)}{D(U)R_i(Y)},&
 f_e&=e^{A(U_e;X_x,X_y)}-1,\\
 f_p&=\exp\{-2(3-\Re\tr U_p)/g^2\}-1,&
 |f_p|&\le12/g^2 .
\end{align*}
Expand every edge and plaquette. A polymer is a nonempty connected selection, with connectivity by common vertices. A plaquette carries its four vertices. Disjoint vertex supports have independent integrals, since they also have disjoint edge variables. The weight $w(\gamma)$ is the integral of the selected factors, and compatibility is disjointness. Write $|\gamma|$ for the number of vertices in the support.

\begin{lem}\label{activity}
For some constant $C_0$ the integral of the absolute product of the selected factors is at most $(C_0/\ell)^{|\gamma|}$.
\end{lem}
\begin{proof}
Only after fixing the selection, split its vertex integrals at $r=1$ into small and large parts. The number of splits is at most $2^{|\gamma|}$. For an edge with endpoint radii $r,s$, the following absolute bounds hold:
\[
 |f_e|\le
 \begin{cases}
 e\,rs& r,s\le1,\\
 rs e^r& r>1,\ s\le1,\\
 e^{rs}& r,s>1 .
 \end{cases}
\]
The last inequality uses the reality of $A$. A small vertex on a selected edge supplies at least one power of its radius and hence a factor $C/\ell$ by Lemma~\ref{shell}.

At a large vertex allocate its diagonal Gaussian equally among all incident edges, selected or otherwise. A selected edge between two large vertices then costs at most $e^{-(r-s)^2/2}$. A selected edge to a small vertex, after extracting the small radius, costs at most $r e^{r-r^2/2}$. An unselected incidence leaves $e^{-r^2/2}$. Both of the latter factors are bounded and integrable on $[1,\infty)$ against $\dd r/r$.

For a vertex isolated in the graph of selected large-to-large edges, retain one of these integrable factors. For a component of size at least two retain one spanning tree. Remove leaves until an edge remains, using
\[
 \sup_{s\ge1}\int_1^\infty e^{-(r-s)^2/2}\frac{\dd r}{r}<\infty .
\]
For the last two vertices use $2/(rs)\le r^{-2}+s^{-2}$ to integrate both together. The radial estimate now charges $C/\ell$ to every large vertex, even if the component fills a periodic box.

A small vertex touched only by plaquettes can be charged to one of them, at most four charges per plaquette, since $12/g^2\ll\ell^{-4}$. All remaining constants are at most exponential in the support size by bounded lattice degree. This proves the lemma.
\end{proof}

\subsection{Convergence and local insertions}
At most $C_1^s$ polymers of size $s$ contain a given vertex. One may encode a connected support by a doubled spanning-tree walk and then specify the incident selections with boundedly many bits per vertex. Choose $C_2$ large, then $g_0$ large, and put $\rho=\log\ell-C_2>0$. Lemma~\ref{activity} gives the Koteck\'y--Preiss bound
\begin{equation}\label{KP}
 \sum_{\eta:\,\eta\ {\rm incompatible\ with}\ \gamma}
 |w(\eta)|e^{(1+\rho)|\eta|}\le |\gamma| .
\end{equation}
Indeed each vertex costs at most the sum of a geometric series of ratio $C_0 C_1 e^{1-C_2}$, which can be made less than $1/4$. We use \cite{KP} with the activities enlarged by $e^{\rho|\eta|}$. In the log partition function the absolute sum of clusters touching a specified vertex, weighted by $e^{\rho S}$ with $S$ the sum of polymer sizes \emph{with multiplicities}, is bounded uniformly. This also follows by rooting a cluster at a polymer through that vertex. The tree bound sums the descendants of each root $\gamma$ to at most $e^{|\gamma|}$ by \eqref{KP}, and the remaining root sum is bounded by the same geometric series.

For a bounded local test $F$ choose a finite connected support containing the endpoints of every link it uses. Insert $1+uF$ before expanding. Treat the selected test as a single marked factor joining the entire support. For two tests insert $(1+uF)(1+vG)$. The coefficient of $uv$ in the log partition function is $\Cov(F,G)$. In a marked polymer the vertices touched only by marks need no small factor. For a mark on $k$ sites we may compensate by taking
\[
 |u|\le (1+\|F\|_\infty)^{-1}(C_3\ell)^{-k}.
\]
For two fixed supports the choices of marks multiply the counting bound by at most four, so $C_2$ can be chosen independently of the supports. Equivalently, encode the marked connected supports by their fixed lattice trees, with one extra bit per marked factor. Thus the weighted expansion bounds each coefficient after division by the chosen mark radii. The bound is uniform over the unit ball of tests on fixed supports.

The union of supports in a contributing cluster is connected, so $S$ is at least the distance between the marks. Removing the exponential weight gives
\begin{equation}\label{cluster}
 |\Cov(F,G)|\le C(F,G,g)e^{-\rho\,\operatorname{dist}(\supp F,\supp G)}
\end{equation}
with a constant independent of the separation. For a single mark, any difference between periodic and open expansions in the bulk must reach the boundary of their common neighborhood. The same estimate gives convergence of local marginals in total variation. Their consistent limits define a translation-invariant probability law.

We record two consequences for fixed supports. First, a link-only test differs in expectation from its independent Haar average by $O(\ell^{-1})$. For a mark on $k$ sites the terms with $S\ge k+1$ contribute $O(\ell^{-1})$ after division by the mark radius. At $S=k$ the isolated mark gives the Haar average. Each of the finitely many other terms contains an interaction and costs at least one factor $O(\ell^{-1})$ by the activity estimates. Second, if cancellation forces every site of a mark to contribute a small factor inside its polymer, one may use a mark radius independent of $\ell$. The absolute sum with $S\ge s$ is then $O_s(\ell^{-s})$. The same conclusion holds for a shell indicator supported in $1/3\le r\le1/2$, by Lemma~\ref{shell}. When finitely many logarithmic orders are needed, all terms containing a plaquette factor can be discarded at a cost $O_M(\ell^{-M})$ for any fixed $M$. To see this, first truncate at $S\ge M+\sum k+1$ using the general mark radii. In the finitely many remaining clusters anchored at the marks one keeps the explicit $12/g^2$ and uses the integrable estimates of Lemma~\ref{activity} elsewhere.

\subsection{Reflection and the operator upper bound}
Take symmetric open boxes. For reflection through a time slice, conditioning on the fields and spatial links of that slice separates the two halves. Integration of a test against its conjugate reflection gives a squared modulus. For reflection through the midpoint of a time edge, gauge-transform the crossing links to the identity. They have disjoint endpoints. For fixed values of these links, the transformation preserves the other measures and the gauge-invariant tests, and the crossing-link integration then gives one. After separating the same-side factors the cross terms are products of exponentials of positive multiples of real inner products. For spatial links the inner product is $\Re\tr(U_+U_-^*)$ and for the fields it is the Euclidean inner product of the two triples. The exponential series gives sums of reflected squares. Absolute integrability follows by Cauchy--Schwarz in the real coordinates, absorbing each cross term by its two diagonal squares and using \eqref{far} for the remaining tails. Both positivities pass to the local limit.

Let $\tau$ be the forward shift on bounded gauge-invariant local tests supported at nonnegative times, and $\Theta$ the antilinear reflection through time zero, with edges reoriented by inversion as needed. Use the positive form $\br FG=\E[(\Theta F)G]$. Translation invariance makes $\tau$ symmetric. For $b_j=\br{\tau^jF}{\tau^jF}$ one has $b_j\le\|F\|_\infty^2$ and $b_j^2\le b_{j-1}b_{j+1}$ for $j\ge1$. Thus $b_1\le b_0$, also if $b_0=0$. After quotient and completion the shift is a self-adjoint contraction $T$. Midpoint positivity applied to $\tau F$ gives $\br F{TF}\ge0$.

For centered $F$, the moments $\br F{T^jF}$ decay at least as fast as $e^{-\rho j}$ by \eqref{cluster}. A positive measure on $[0,1]$ with these moments has support in $[0,e^{-\rho}]$. Centered local tests span a dense subspace orthogonal to the constant state. Hence
\begin{equation}\label{upper}
 \|T_\perp\|\le e^{-\rho}=e^{C_2}/\ell .
\end{equation}

\section{Which edges must contribute?}
For independent Haar links the two holonomies are independent Haar conditional on their common first edge. Irreducibility of the complexified adjoint representation gives
\[
 \int D(U)_{ij}\dd U=0,\qquad
 \int D(U)_{ij}D(U)_{kl}\dd U=\tfrac18\delta_{ik}\delta_{jl}.
\]
In particular the second term of \eqref{obsX} is the projection of the first onto functions of the two separate conjugacy classes. Their squared norms are $1/64$ and $1$, respectively, in that order. Thus the Haar variance of $\Xi$ is $63/64$. The Haar variance of $B$ is positive by continuity and nonconstancy. This proves the zero-time claims by local convergence to Haar as $g\to\infty$.

For $B$ the fundamental representation gives
\[
 \int B(U,V)\dd V=-\tfrac23\chi(U),
\]
since $\tr((UV-VU)^*(UV-VU))=6-2\Re\tr(UVU^*V^*)$ and the mean trace is $|\tr U|^2/3$. The analogous identity holds with $U,V$ reversed. Write
\begin{equation}\label{splitB}
 B=-\tfrac23(\chi(U)+\chi(V))+B_0 .
\end{equation}
Both $B_0$ and $\Xi$ have integral zero in either Haar argument separately.

Each plaquette consists of the common edge $xz$ followed by a three-edge path from $z$ back to $x$. With no selected plaquette factor, a free edge on either of the two return paths kills a $B_0$ or $\Xi$ mark by Haar integration. Thus all six distinct path edges must be selected, charging all six sites. A single character mark $\chi(U)$ or $\chi(V)$ requires all four edges of its square and charges four sites. These statements apply within a single marked polymer, since one integrates its weight separately. For marks on adjacent time slices the two spatial edge sets and vertex sets are disjoint. By the weighted bounds above,
\begin{equation}\label{upperC}
 |\E O|\ll\ell^{-k_O},\qquad 0\le C_O(1)\ll\ell^{-2k_O}.
\end{equation}
For $B$ we use \eqref{splitB} and apply the bounds separately to its three summands. For a character mark we use only its own square as support.

The lower bound will follow by coupling each observable to a bounded, gauge-invariant test on the next slice. Let $y=x+e_4$ and $I_y=\one_{\{1/3\le r_y\le1/2\}}$. Its variance is $O(\ell^{-1})$ by the one-site mark estimate. We shall prove
\begin{equation}\label{mixed}
 \Cov(\Xi_x,I_y)\asymp\ell^{-7},\qquad
 -\Cov(B_x,I_y)\asymp\ell^{-5}.
\end{equation}

\section{Positive lower bounds on the smallest supports}
In the bulk write $m=m_8$. Define a scalar function $H$, a matrix kernel $K$ and a scalar function $L$ by
\begin{align*}
 H(X,Y)&=\int e^{A(U;X,Y)}\dd U,&
 K(X,Y)&=\int D(U)e^{A(U;X,Y)}\dd U,\\
 L(X)&=\int \one_{\{1/3\le r_Y\le1/2\}}\big(H(X,Y)-1\big)\dd m(Y).
\end{align*}
We use the same letter $K$ for the operator on $L^2(m;\R^8)$. It is Hilbert--Schmidt by $|A|\le r_Xr_Y$ and the densities containing $e^{-4r^2}$. Reversal of an edge transposes the kernel. Its constant term is zero, so the exponential in the definition of $K$ can also be replaced by the selected edge factor $f_e$.

\begin{lem}\label{positive}
We have $L\ge0$ everywhere and $L\gg\ell^{-1}$ on $\mathcal A$. The operator $K$ is positive and has a unit test vector $h$ supported on $\mathcal A$ with $\br h{Kh}\gg\ell^{-1}$.
\end{lem}
\begin{proof}
The Haar mean of $A$ is zero. Jensen gives $H\ge1$. For $X,Y\in\mathcal A$, $|A|\le1/4$ and
\[
 \int A^2\dd U=\tfrac18\left\|\sum_i R_i(X)\otimes R_i(Y)\right\|^2 .
\]
The first summand in the tensor has norm at least $0.99^2 r_Xr_Y$, and the rest together have norm at most $(1-0.99^2)r_Xr_Y$. The lower bound for $L$ follows from $e^t\ge1+t+e^{-1/4}t^2/2$ on this interval and Lemma~\ref{shell}.

To prove positivity of $K$, expand the exponential. In degree $j$ its quadratic form is $1/j!$ times the quadratic form of the Haar projection
\[
 \int D(U)\otimes(I_3\otimes D(U))^{\otimes j}\dd U
\]
on the vector $\int h(X)\otimes(R_1(X),R_2(X),R_3(X))^{\otimes j}\dd m(X)$. This holds for every test vector, first by truncation and then by domination with $e^{r_Xr_Y}$ in the Hilbert--Schmidt norm. Thus every term is positive semidefinite. The term of degree one has kernel
\[
 K_1(X,Y)=\tfrac18\sum_iR_i(X)R_i(Y)^t.
\]
Taking $h$ to be $\one_{\mathcal A} R_1$ divided by its $L^2$ norm gives $\br h{Kh}\ge\br h{K_1h}\ge\|\one_{\mathcal A} R_1\|_2^2/8\gg\ell^{-1}$.
\end{proof}

\subsection{The seven-site term}
Let $P M=M-\tr(M)I_8/8$ on real matrices and use the Frobenius norm. Then $\Xi=\br{PD(U)}{PD(V)}$ for the Frobenius inner product. For the two endpoint fields $X$ at $x$ and $Z$ at $z$ put
\[
 W(X,Z)=\int e^{A(U_0;X,Z)}
          \|P(D(U_0)K^3(Z,X))\|^2\dd U_0 .
\]
We claim
\begin{equation}\label{seven}
 \Cov(\Xi_x,I_y)=\int W(X,Z)L(X)\dd m(X)\dd m(Z)+O(\ell^{-8}).
\end{equation}

Indeed the two marks force seven distinct sites. Discard plaquette factors at the stated precision. A connected cluster of total size seven must be a single polymer, since two or more mutually connected polymers require at least one repeated vertex. No extra site can occur. Among the six spatial vertices there are exactly the six path edges and the common first edge. The only edge to $y$ is $xy$. Since the marks must be joined, that edge must be selected. Integrating it with the shell mark gives $L(X)$, with the subtraction of $1$ required by connectivity. Conditional on $X,Z$ and the common edge $U_0$, the two paths have separate internal variables. Each selected three-edge path gives $K^3(Z,X)$ by successive integration. The common edge can be absent or selected, which sums to $e^{A(U_0;X,Z)}$. The two projected path integrals now give the squared norm in $W$. All other clusters have total size at least eight, with every marked vertex charged, proving \eqref{seven}.

For any real eight-by-eight matrix $M$,
\[
 \int\|P(D(U)M)\|^2\dd U=\tfrac{63}{64}\|M\|^2
\]
by the second Haar moment. For $X,Z\in\mathcal A$ the exponential in $W$ is at least $e^{-1/4}$. Write $P_{\mathcal A}$ for multiplication by the shell indicator $\one_{\mathcal A}$. Positivity and Jensen's inequality for the spectral measure of $h$ give
\[
 \int_{\mathcal A\times\mathcal A} W\dd m\dd m
 \gg\|P_{\mathcal A}K^3P_{\mathcal A}\|_{\HS}^2
 \ge|\br h{K^3h}|^2\ge\br h{Kh}^6\gg\ell^{-6}.
\]
Use $L\ge0$ and its lower bound on $\mathcal A$ to obtain the first lower bound of \eqref{mixed}. The seven-site estimate also gives the matching upper bound. The power estimate uses the spectral measure of a single operator and requires no monotonicity of cubing in the operator order.

\subsection{The five-site term}
For a character of one square, the smallest mixed cluster contains its four vertices and $y$. Its four edges are forced by Haar cancellation, and the edge $xy$ is again the only possible bridge. Integration around the square gives
\[
 \Cov(\chi(U),I_y)=\int L(X)\tr K^4(X,X)\dd m(X)+O(\ell^{-6}).
\]
Here the diagonal is defined by the four kernel integrals. It is nonnegative since $\tr K^4(X,X)=\int\|K^2(X,Z)\|^2\dd m(Z)$. In particular
\[
 \int_{\mathcal A}\tr K^4(X,X)\dd m(X)
   =\|K^2P_{\mathcal A}\|_{\HS}^2\ge\|K^2h\|^2\ge\br h{Kh}^4\gg\ell^{-4}.
\]
The same value occurs for the other square by symmetry. The $B_0$ term of \eqref{splitB} has mixed correlation $O(\ell^{-7})$ by the six forced sites and the additional shell site. This proves the second comparison in \eqref{mixed}, including its sign.

\section{The spectral weight carried by the two tests}
Let $v,u$ be the centered time-zero states associated with $O$ and $I$, respectively. Since these tests lie on the reflection plane,
\[
 \|u\|^2\ll\ell^{-1},\qquad
 \br u{Tu}\ll\ell^{-2},\qquad
 |\br v{Tu}|\asymp\ell^{-(k_O+1)}
\]
by \eqref{upper} and \eqref{mixed}. Cauchy--Schwarz first for the form of $T$ and then for the Hilbert space inner product gives
\[
 C_O(1)\ge\frac{|\br v{Tu}|^2}{\br u{Tu}}\gg\ell^{-2k_O},
 \qquad
 C_O(2)\ge\frac{|\br v{Tu}|^2}{\|u\|^2}\gg\ell^{-(2k_O+1)}.
\]
Together with \eqref{upperC} this implies $C_O(2)/C_O(1)\gg1/\ell$, proving the missing lower bound in \eqref{norm}.

For $m_j=\int t^j\dd\nu_O(t)=C_O(j)/C_O(0)$, the probability measure $t\dd\nu_O(t)/m_1$ has mean at least $b/\ell$ and support in $[0,C/\ell]$. Its moments of order $j-1$ give \eqref{decay} by Jensen's inequality for $j\ge2$, with equality for $j=1$ in the bounds on the ratio. Set $\delta=b/2$. Then
\[
 \frac b\ell m_1\le m_2\le
 \frac{\delta}{\ell}m_1+\frac C\ell\int_J t\dd\nu_O(t).
\]
Hence $\int_J t\dd\nu_O(t)\asymp m_1$ and $\nu_O(J)\asymp\ell m_1$, proving \eqref{window} and Theorem~\ref{main}. The four extra powers of $\ell^{-1}$ come from the two additional spatial sites required on each of the two slices after the separate class contributions have been removed.

\newpage
\section*{Reproducibility}
The ancillary file \texttt{orientation\_pair.py} checks the opening
example symbolically. The program \texttt{verify.py} checks low-order
moments, the two observables, the minimal supports and a finite
matrix approximation to the positive kernel. The infinite-volume
estimates and spectral bounds rely on the proofs above.
With NumPy and SymPy installed, run \texttt{python3 -IB anc/run.py}
from the extracted source directory. The output is recorded in
\texttt{anc/verification.txt}.

\section*{Research direction, AI assistance and human review}
Rui Hao directed the research on the complex geometry of integers. He selected the comparison of 30 and 60 degrees to illustrate how relative orientation can distinguish configurations with the same commutator norm.

OpenAI's ChatGPT and Codex assisted with the mathematical arguments, proof review, verification programs, computations and preparation of the manuscript. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\textit{Rights notice.} HEX NOAI 1.0. No permission is granted
to use this manuscript for training or fine-tuning AI models without
the rights holder's express written consent.


\begin{thebibliography}{9}
\bibitem{AW} P. Austing and J. F. Wheater, \emph{The convergence of Yang--Mills integrals}, J. High Energy Phys. \textbf{02} (2001), 028. \href{https://arxiv.org/abs/hep-th/0101071}{arXiv:hep-th/0101071}.
\bibitem{KP} R. Koteck\'y and D. Preiss, \emph{Cluster expansion for abstract polymer models}, Commun. Math. Phys. \textbf{103} (1986), 491--498. \href{https://www.math.ucla.edu/~biskup/290k.1.24w/PDFs/Kotecky-Preiss.pdf}{Article}.
\bibitem{Mu} G. M\"unster, \emph{Strong coupling expansions for the mass gap in lattice gauge theories}, Nucl. Phys. B \textbf{190} (1981), 439--453. \href{https://doi.org/10.1016/0550-3213(81)90570-8}{doi:10.1016/0550-3213(81)90570-8}.
\bibitem{OS} K. Osterwalder and E. Seiler, \emph{Gauge field theories on a lattice}, Ann. Physics \textbf{110} (1978), 440--471. \href{https://doi.org/10.1016/0003-4916(78)90039-8}{doi:10.1016/0003-4916(78)90039-8}.
\bibitem{Su} P. Suranyi, \emph{Effective action for adjoint representation Higgs-SU($N$) gauge systems on a lattice}, Phys. Lett. B \textbf{164} (1985), 342--346. \href{https://doi.org/10.1016/0370-2693(85)90338-7}{doi:10.1016/0370-2693(85)90338-7}.
\end{thebibliography}
\end{document}